\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=151mm,height=230mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{173B54}
\definecolor{sea}{HTML}{00695D}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdftitle={CGI 77 — Recovering Matrix Words in an Unknown Basis and the Exact Capacity of Binary Experiments}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\cut}[1]{\langle #1\rangle}

\author{Rui Hao}
\date{}
\title[CGI 77 --- Recovering matrix words in an unknown basis]{CGI 77 --- Recovering Matrix Words in an Unknown\\
Basis and the Exact Capacity of Binary Experiments}
\dedicatory{\upshape This is the seventy-seventh paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
A binary experiment conjugates every occurrence of selected letters in a matrix word by a fixed translation. We observe the products in one unknown basis. For \(3\times3\) upper triangular generators with diagonal \(1,t_i,\ell_i\), \(0<|\ell_i|<|t_i|<1\), and known ratios \(q_i=t_i/\ell_i\) with \(|q_i|>7\), we characterize the designs that recover every word throughout this class. Their columns represent distinct nontrivial cuts. Whenever the cuts of a three-block partition all occur, their chosen sides must be the three blocks or their three complements. For \(m=4s+3\) experiments the largest alphabet has \(\sum_{j=s+1}^{2s+1}\binom{m}{j}\) letters, and the maximizing family is unique up to reversing all orientations. With seven experiments the capacity rises from 41 to 56 when we drop the requirement of an all-off row. For general \(m\) the deficit from \(2^{m-1}-1\) has order \(\binom{m}{\lfloor m/4\rfloor}\). The results also hold for cyclic words with a common starting point across experiments. For eight generators from a connection on the integer-punctured plane, five experiments are necessary and sufficient even though the smallest multiplier has modulus \(\sqrt{e}\).
\end{abstract}
\maketitle

\section{The experiment and its capacity}

Consider two cycles with two occurrences each of \(A\) and \(B\).
In \(AABB\) the equal letters are adjacent. In \(ABAB\) they alternate.
Upper triangular products for these two words have the same diagonal,
so their traces and spectra agree. A common unknown basis still lets
us compare differences between experiments.

Set both multipliers to \(8\). Switch \(A\) in experiments
\(1,2\) and \(B\) in experiments \(1,3\) of a seven-row design.
Rows \(2,3\) then switch \(A\) alone and \(B\) alone, respectively.
Row \(4\) switches neither of these two letters, though it can switch
others. Lemma~\ref{readout} below recovers the ratio of the two
responses relative to row \(4\). For these words it is the ratio of
the sums of the positional weights \(512,64,8,1\) at the occurrences
of \(A\) and \(B\).
\begin{center}
\begin{tabular}{@{}lrrcl@{}}
\toprule
Word & \(A\) sum & \(B\) sum & Ratio & Ratios over all starting points \\
\midrule
\(AABB\)& \(576\) & \(9\) & \(64\) & \(64,\ 57/8,\ 1/64,\ 8/57\)\\
\(ABAB\)& \(520\) & \(65\) & \(8\) & \(8,\ 1/8\)\\
\bottomrule
\end{tabular}
\end{center}
The two sets of ratios are disjoint. The observer can therefore
distinguish the cycles even without knowing the starting point.

\subsection*{Model}
Let \(\mathcal A\) be a finite alphabet with at least two letters. For
\(i\in\mathcal A\) fix
\begin{equation}\label{model}
 T_i=\begin{pmatrix}1&*&*\\0&t_i&*\\0&0&\ell_i\end{pmatrix},
 \qquad 0<|\ell_i|<|t_i|<1,\qquad q_i=t_i/\ell_i .
\end{equation}
The starred entries are arbitrary complex numbers. The common probe is
\[
 P=\begin{pmatrix}I_2&w\\0&1\end{pmatrix},
 \qquad w=(w_1,p)^{\mathsf T},\quad p\ne0.
\]
A design consists of \(m\) rows of bits \(a_{ri}\), indexed by
\(r\in[m]=\{1,\ldots,m\}\) and \(i\in\mathcal A\).
It is fixed before any data are seen. In row \(r\) use
\(T_{ri}=P^{a_{ri}}T_iP^{-a_{ri}}\). The word \(u=i_1\cdots i_L\)
is written in traversal order. The data are
\begin{equation}\label{experiment}
 Z_r=S T_{r i_L}\cdots T_{r i_1} S^{-1},\qquad r\in[m],
 \qquad S\in\GL_3(\C).
\end{equation}
The input may be empty. The receiver knows the design and the
multipliers \(q_i\), with exact arithmetic, and receives neither \(S\)
nor \(SPS^{-1}\). The products are compared up to a single simultaneous
similarity. All occurrences of one letter use the same bit within a row.

A cyclic word is a word modulo rotation, with its multiplicity retained.
All rows use the same cut of the circle. The cut can be arbitrary and
unknown. Recovering the word at that cut suffices to recover the cyclic
word. All our negative results also apply if reversal is allowed.

Write \(A_i=\{r:a_{ri}=1\}\). A \emph{cut} is an unordered pair
\(\cut A=\{A,[m]\setminus A\}\) with both sides nonempty. The choice
of \(A\) as the column support orients the cut. Call a family of
oriented cuts \emph{admissible} if no cut occurs twice and the following
condition holds for every partition into three nonempty blocks
\(X,Y,Z\). If \(\cut X,\cut Y,\cut Z\) all occur, their chosen sides are
either \(X,Y,Z\), respectively, or their three complements.

\begin{thm}[Design criterion]\label{criterion}
Suppose \(\min_i|q_i|>7\). A design recovers every word for every
system \eqref{model} in this range if and only if its columns form an
admissible family of nontrivial oriented cuts. The same criterion holds
for cyclic words. Each forbidden configuration gives a collision for a
single fixed system with all \(q_i=8\).
\end{thm}

Let \(N_m\) be the largest size of an admissible family and set
\(D_m=2^{m-1}-1-N_m\). By Theorem~\ref{criterion}, \(N_m\) is the
universal alphabet capacity for \(m\ge3\).

\begin{thm}[Capacity]\label{capacity}
For \(m=4s+3\), \(s\ge0\),
\begin{equation}\label{cap}
 N_m=\sum_{j=s+1}^{2s+1}\binom mj .
\end{equation}
The only maximizing supports are all sets of sizes \(s+1,\ldots,2s+1\)
or their complements. For all \(m\ge4\), putting \(s=\lfloor m/4\rfloor\),
\[
 \frac1{14}\binom ms\ \le D_m\le\frac32\binom ms .
\]
\end{thm}

For seven experiments the maximizing design assigns one letter to
each pair and each triple of rows. This gives
\(\binom72+\binom73=21+35=56\) letters, including the two in our
opening example. If one row must leave every letter unchanged,
the partition-free theorem \cite{FK1} gives
\(\binom63+\binom64+\binom65=20+15+6=41\) by \eqref{ref}.
Freeing that row gains 15 letters, an increase of \(36.59\%\)
with the same number of experiments.

For eight specific generators outside the uniform expansion range we
prove the following stronger statement about individual systems.

\begin{thm}[Five experiments]\label{eight}
Suppose the eight values of \(\log |q_i|^2\), in order, are
\[
 1,\ 4,\ 20,\ 42,\ 98,\ 164,\ 274,\ 356 .
\]
For each fixed system \eqref{model} the minimum number of experiments
is five, both for words and for cyclic words. Four rows always admit
two indistinguishable words of length eight with identical multiplicities
which differ even modulo rotation and reversal.
\end{thm}

Section~\ref{application} derives these weights from a triangular
connection on the integer-punctured plane. The upper bound uses a
distinguished slow letter. The lower bound only uses the simple
spectrum in \eqref{model}.

\subsection*{Related problems}
Freeness concerns unique factorization of a product in a fixed
semigroup \cite{CN}. The simultaneous similarity classes in
\eqref{experiment} carry no such multiplication in general. For example,
two separately conjugated products can have arbitrary relative bases.
The two-loop positive-word example in \cite[Section~9]{H1}
uses the matrix product in a fixed basis. The trace tests in
\cite{H2} append reference paths to rank-two monodromy matrices.
Here each intervention changes an entire letter class before
multiplication. The trace of every word in the resulting tuple is
independent of the order of the unknown word at fixed multiplicities.

If a row is entirely off, an established theorem on partition-free
families \cite{FK1} gives the capacity. Allowing both orientations
changes the exponent of the deficit. We adapt the circular arrangement
of Frankl and Kupavskii \cite[Sections 2--3]{FK2} to four-block partitions
in which all four single-block cuts may occur. In that case missing
two-block cuts supply the extra terms in the counting inequalities.

\section{The observable projective vector}\label{projective}

Set \(V=\C^m/\C\one\) and let \(c_i\) denote the class in \(V\) of
the binary column \(a_i\). For \(v\in V\) write \(v_{rs}=v_r-v_s\)
and \(\|v\|_{\osc}=\max_{r,s}|v_{rs}|\).
For a nonempty word put
\[
 Q(u)=\prod_{h=1}^L q_{i_h},\qquad
 G(u)=\sum_{h=1}^L
 (1-q_{i_h}^{-1})\,c_{i_h}\prod_{b<h}q_{i_b}^{-1}.
\]
Take \(Q(\varnothing)=1\), \(G(\varnothing)=0\). Then
\begin{equation}\label{rec}
 G(uv)=G(u)+Q(u)^{-1}G(v).
\end{equation}

\begin{lem}\label{readout}
The observations determine \(Q(u)\), the vanishing of \(G(u)\), and
the projective class \([G(u)]\) whenever \(G(u)\ne0\).
\end{lem}
\begin{proof}
The identity tuple identifies the empty word. Otherwise the product
has diagonal \(1,t,\ell\), with moduli in strictly decreasing order,
so its spectrum gives \(Q=t/\ell\). In the original flag a row
difference \(D_r=Z_r-Z_1\) has only a last column. In the last two
coordinates division by the final diagonal entry gives an affine map
\(y\mapsto q_i y+b_i\). Switching adds \(p(1-q_i)\) to \(b_i\).
Composition gives
\[
 (D_r)_{23}=-\ell p Q\,G(u)_{r1}.
\]
Consequently \((Z_1-I)D_r\) is the scalar on the right times
\((Z_1-I)e_2 e_3^{\mathsf T}\), a nonzero matrix since \(t\ne1\).
This proportionality survives simultaneous similarity. A nonzero entry
of any nonzero member gives all ratios.
\end{proof}

In the opening example, subtract the response for row \(4\).
By the lemma, \(H_r=(Z_1-I)(Z_r-Z_4)\) for \(r=2,3\) are multiples
of a common nonzero matrix, with \(H_2=(G(u)_{24}/G(u)_{34})H_3\).
Here \(H_3\ne0\). Multiplying both differences in \(G\)
by \(8^3/(1-1/8)\) gives the two integer sums in the table.

The last step of the readout need not extend continuously to tuples of diagonal
matrices. Simultaneous conjugation in the original flag by
\(\diag(x^2,x,1)\) and passage to \(x\to0\) sends all rows to the same
diagonal. Any continuous invariant defined also at that diagonal tuple
therefore loses order. This includes all polynomial invariants.

\begin{lem}\label{forbidden}
For nontrivial, distinct cuts, admissibility is equivalent to the
absence of a relation \(c_i+c_j=c_k\). Equivalently, for every
\(i\ne j\) and every \(h\), \(c_i-c_j\) is not a scalar multiple of
\(c_h\).
\end{lem}
\begin{proof}
A relation says that \(a_i+a_j-a_k\) is constant. Since all columns
are nonconstant its constant is zero or one. In the first case two
chosen sides are disjoint and their union is the third. In the second
case this holds after complementing all three. These are precisely
the mixed orientations on a three-block partition, after relabeling.
If the difference of two distinct columns is constant on each side
of a third cut, the two values lie in \(\{-1,0,1\}\). Equal values
would give identical columns. Values differing by two would give
complementary columns. A difference of one gives a relation as above.
The converse follows by subtraction.
\end{proof}

\subsection*{Separation after a common prefix}
Let \(R=\min_i|q_i|>7\), \(\varepsilon=2/(R-1)\) and
\(\eta=(1+\varepsilon)/R\). Summing a geometric series gives
\(\|G(u)\|_{\osc}\le1+\varepsilon\). If \(u\) starts with \(h\),
\eqref{rec} gives
\begin{equation}\label{close}
 |G(u)_{rs}-(a_{rh}-a_{sh})|\le
 \begin{cases}
 \eta & a_{rh}=a_{sh},\\
 \varepsilon & a_{rh}\ne a_{sh}.
 \end{cases}
\end{equation}
Thus a nonempty word with nonconstant first column has nonzero \(G\).
For nonzero \(v,w\in V\) put
\[
 \delta([v],[w])=
 \frac{\max_{r,s,b,d}|v_{rs}w_{bd}-w_{rs}v_{bd}|}
 {\|v\|_{\osc}\|w\|_{\osc}} .
\]
This vanishes exactly on proportional pairs.

\begin{prop}\label{quant}
Suppose the design is admissible. If \(u,v\) have longest common
prefix \(z\) and both continue beyond \(z\), then
\begin{equation}\label{sep}
 \frac{R-7}{(R-1)(1+\varepsilon)^2}
 \le |Q(z)|\,\delta([G(u)],[G(v)])
 \le \frac{4(1+\varepsilon)^2}{(1-\varepsilon)^2}.
\end{equation}
\end{prop}
\begin{proof}
Write \(u=zu'\), \(v=zv'\) and let \(i,j\) start \(u',v'\),
respectively. Put \(D=G(u')-G(v')\) and \(\Delta=a_i-a_j\).
Then \(G(u)-G(v)=D/Q(z)\).
The upper bound follows from \(\|D\|_{\osc}\le2(1+\varepsilon)\)
and \(\|G(u)\|_{\osc},\|G(v)\|_{\osc}\ge1-\varepsilon\).

Let \(h\) start \(u\), including when \(z\) is empty.
Lemma~\ref{forbidden} gives rows \(r,s\) on the same side of
\(\cut{A_h}\) with \(\Delta_r\ne\Delta_s\). If the values differ by
one, exactly one of the two columns \(a_i,a_j\) changes between these
rows. Thus \(|D_{rs}|\ge1-\varepsilon-\eta\). A difference of two
gives the stronger bound \(2-2\varepsilon\).
Choose a row \(d\) on the opposite side of \(\cut{A_h}\).
One of \(b=r,s\) satisfies \(|\Delta_b-\Delta_d|\le1\), since
\(\Delta\) takes values in \(\{-1,0,1\}\). Hence
\[
 |D_{bd}|\le1+2\varepsilon,\qquad
 |G(u)_{rs}|\le\eta,\qquad |G(u)_{bd}|\ge1-\varepsilon .
\]
The corresponding minor of \(D,G(u)\) has modulus at least
\[
 (1-\varepsilon-\eta)(1-\varepsilon)-\eta(1+2\varepsilon)
 =\frac{R-7}{R-1}.
\]
Divide by \(|Q(z)|\) and the two oscillation norms.
\end{proof}

A proper prefix has strictly smaller \(|Q|\). This proves sufficiency
in Theorem~\ref{criterion} and gives a finite exact decoder by
enumerating lengths at most \(\log|Q|/\log R\). The optimal universal expansion threshold in this criterion remains open. Estimate \eqref{sep} concerns normalized
projective data. The unknown basis can be arbitrarily ill-conditioned.

\subsection*{Collisions for the converse}
Take every \(T_i=\diag(1,q^{-1},q^{-2})\) with \(q=8\), and
\(w=(0,1)^{\mathsf T}\). For words of the same positive length only
entry \(23\) varies. Conjugation by \(I+bE_{23}\) shifts this entry
by an arbitrary constant in all rows since the diagonal entries differ.
Diagonal conjugation scales it by any common nonzero scalar. Thus
proportional nonzero \(G\)'s, or two zero \(G\)'s, give equivalent tuples.

A constant column and any other column, or two columns representing
the same cut, span at most a line in \(V\). The words \(iijj\) and
\(ijij\) collide. If at least one column is nonconstant, the first
nonconstant term dominates all later terms in a row difference with
geometric ratio \(1/8\). For a relation \(c_i+c_j=c_k\) among distinct
cuts, take \(x=1/q\). Then
\[
 \begin{aligned}
 G(ijij)&=(1-x)(1+x^2)(c_i+x c_j),\\
 G(ikkj)&=(1-x)(1+x+x^2)(c_i+x c_j).
 \end{aligned}
\]
The latter words have different multiplicities. Both collisions involve
distinct cyclic words even modulo reversal.
This completes the proof of Theorem~\ref{criterion}.

\begin{ex}[Small expansion]
The three singleton supports on three rows are admissible. Write their
classes as \(c_0,c_1,c_2\), so that \(c_0+c_1+c_2=0\). In the diagonal
system just used, change \(q\) to \(2\). Then
\(2c_1+c_2=-(2c_0+c_2)\), and the words \(12\) and \(02\) collide.
This shows that some restriction on expansion is necessary.
\end{ex}

\section{Counting admissible cuts}\label{count}

\subsection*{A prescribed reference row}
If the first row is zero, choose representatives in \(V\) with
first coordinate zero. The remaining columns are indicators of
nonempty subsets of \(d=m-1\) points. The relation excluded in
Lemma~\ref{forbidden} says precisely that two disjoint members and
their union all occur. By the partition-free theorem of Kleitman
and Frankl--Kupavskii \cite{FK1}, the maximum for \(d=3u+r\),
\(r\in\{0,1,2\}\), \(d\ge2\), is
\begin{equation}\label{ref}
 \sum_{j=u+1}^{2u+1}\binom dj .
\end{equation}
For \(d=2\) this follows by inspection. The difference between
\(2^d-1\) and \eqref{ref} has order \(\binom d{\lfloor d/3\rfloor}\)
as \(d\) grows. Theorem~\ref{capacity} changes the exponential rate
of that loss from \(H_2(1/3)\) to \(H_2(1/4)\), where
\(H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)\), by Stirling's formula.
A common row of ones gives the same bound by global reversal.

\subsection*{Four-block partitions}
For a partition into four nonempty blocks call the four cuts isolating
one block the \emph{single cuts}. The other three cuts into two pairs
of blocks are the \emph{pair cuts}.

\begin{lem}\label{four}
If all four single cuts are present in an admissible family, at least
two pair cuts are absent.
\end{lem}
\begin{proof}
Mark a block by \(+\) if the chosen side of its cut is that block
and by \(-\) otherwise. The presence of \(AB\mid CD\), where
juxtaposition denotes union, forces equal signs on \(A,B\), equal
signs on \(C,D\), and opposite signs on the two pairs. Apply the
three-block rule to \(A,B,CD\) and \(AB,C,D\). A second pairing
would force equality between two opposite signs.
\end{proof}

For every \(m\) take all cuts whose smaller side has size strictly
greater than \(m/4\). Orient towards the smaller side, breaking ties
arbitrarily. In a three-block partition with all cuts present, each
block has size greater than \(m/4\), so each has size less than \(m/2\).
The family is admissible. Its deficit is
\(\sum_{j=1}^s\binom mj\), at most \(\frac32\binom ms\) because
successive ratios downwards are below \(1/3\).
For the reverse bound take a uniform random ordered partition into
four blocks of prescribed sizes differing by at most one. Each of the
seven cuts is uniform among cuts of its size, a set of cardinality at
least \(\frac12\binom ms\). At least one cut is missing.
The union bound gives \(1\le14D_m/\binom ms\) for an optimal family.
This proves the general estimates of Theorem~\ref{capacity}.

\subsection*{The exact count for \texorpdfstring{\(m=4s+3\)}{m = 4s + 3}}
Let \(b_j=\binom mj\) and let \(x_j\) be the fraction of cuts of
smaller size \(j\) which are absent, \(1\le j\le2s+1\). The goal is
\begin{equation}\label{charge}
 \sum_{a=1}^s b_a(1-x_a)
 \le \sum_{j=s+1}^{2s+1} b_j x_j .
\end{equation}
In a uniformly permuted four-block partition with given block sizes,
the probability that all four single cuts occur is at most half the
sum of the three missing fractions for the pair cuts, by
Lemma~\ref{four}. For \(1\le a<s\) use the sizes
\(a,s+1,s+1,2s+1-a\). If the first cut occurs, either one of the
other three is missing or all occur. Therefore
\begin{equation}\label{low}
 1-x_a\le 2x_{s+1}+x_{2s+1-a}+x_{s+1+a}+\tfrac12 x_{2s+1}.
\end{equation}
At \(a=s\) this argument spends three units of \(x_{s+1}\).
We save one unit by coupling the partitions.

\begin{lem}\label{circle}
For \(s\ge1\),
\[
 1-x_s\le 2x_{s+1}+x_{s+2}+\tfrac12 x_{2s}+\tfrac52 x_{2s+1}.
\]
\end{lem}
\begin{proof}
Arrange the \(m\) points uniformly around a numbered circle.
Let \(B_r\) consist of the \(s+1\) consecutive positions starting
at \(r(s+1)\), with \(r\) read modulo \(m\). Let \(D_r\) be the last
point of \(B_r\) and \(A_r=B_r\setminus\{D_r\}\). The starts visit
all positions since \(\gcd(m,s+1)=1\). In particular,
\[
 B_r,\ B_{r+1},\ B_{r+2},\ A_{r+3}
\]
partition the points. We follow the cyclic block construction of
\cite{FK2} and count separately the partitions with all single cuts
present. In this proof a block is present if its cut occurs.

Assign each present \(A_i\) to the nearest absent block in the list
\(B_{i-1},B_{i-2},B_{i-3}\), in that order. If all three are present,
record a partition of the displayed type with all single cuts present.
Each absent \(B_r\) gets at most three assignments. If it receives
three, then \(B_{r+1},A_{r+2},A_{r+3}\) are present. Move \(D_{r+2}\)
to \(B_r\) to obtain the second partition
\[
 C_r=B_r\cup\{D_{r+2}\},\quad B_{r+1},\quad A_{r+2},\quad A_{r+3}.
\]
Either \(C_r\) is absent or this second partition has all single cuts
present. Each such extra assignment uses its own index \(r\).

Count two assignments per absent \(B_r\), one per absent \(C_r\),
and the two kinds of recorded partitions. Take expectations and divide
by \(m\). Every block of given size is uniform, including \(C_r\).
The first partition has pair-cut sizes \(2s+1,2s+1,2s+1\), the
second \(2s,2s+1,2s+1\). Lemma~\ref{four} gives the claimed sum.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{capacity}]
First let \(s\ge2\). Multiply \eqref{low} by \(b_a\) and the
inequality of Lemma~\ref{circle} by \(b_s\), and add. Write
\(T=\sum_{a=1}^{s-1}b_a<b_s/2\). The coefficient of \(x_{s+1}\)
is \(2(b_s+T)<3b_s=b_{s+1}\). For \(s+2\le j\le2s\) it is
\[
 b_s\bigl(\mathbf1_{j=s+2}+\tfrac12\mathbf1_{j=2s}\bigr)
     + b_{2s+1-j}+b_{j-s-1}
 \le \tfrac{13}{6} b_s<b_j .
\]
The coefficient at \(2s+1\) is \((5b_s+T)/2<11b_s/4<b_{2s+1}\).
This proves \eqref{charge}. All comparisons are strict, so equality
requires precisely the full range of cuts of sizes \(s+1,\ldots,2s+1\).

For \(s=1\), collect the coincident terms in Lemma~\ref{circle}.
Since \(m=7\), this gives
\[
  1-x_1\le \tfrac52 x_2+\tfrac72 x_3,\qquad
  b_1=7,\quad b_2=21,\quad b_3=35 .
\]
Multiplying by \(7\) proves \eqref{charge}, since
\(35/2<21\) and \(49/2<35\). Equality forces
\(x_2=x_3=0\) and hence \(x_1=1\).

When \(s=0\) all three singleton cuts are possible. In every case the
maximal support just found forces the orientation up to global reversal.
Indeed, any two disjoint \((s+1)\)-sets have the same sign since their
complementary remainder has size \(2s+1\). Two \((s+1)\)-sets differing
by one exchange have a common disjoint \((s+1)\)-set. Successive
exchanges connect the entire layer. Complete any set of size
\(j\in[s+1,2s+1]\) to a partition with the other blocks of sizes
\(s+1\) and \(3s+2-j\) to fix its sign. The construction above attains
the bound.
\end{proof}

\section{A lower bound for each fixed system}\label{fixed}

Failure of the three-block rule supplies a bad system, which need not
be the system at hand. Repeated cuts give a stronger obstruction.

\begin{prop}\label{fixedprop}
For each fixed system \eqref{model}, if a column is constant or two
columns represent the same cut, the design fails even for cyclic words
of length eight modulo reversal. The colliding words can be chosen
with four copies each of the same two letters.
\end{prop}
\begin{proof}
Choose two such letters, pairing a constant column with any other
one if necessary. On these letters both columns have the form
\(\alpha_i\one+\beta_i h\) with the same binary vector \(h\).
Divide each matrix by its last diagonal entry and write it as a
two-dimensional affine transformation \((M_i,z_i)\). The switch
replaces \(z_i\) by \(z_i+(I-M_i)w\). Thus every word gives the tuple
\[
 (M,b+h_r v),\qquad r=1,\ldots,m.
\]
The two letter counts fix the diagonal entries of the
upper triangular \(M\). They have distinct moduli greater than one.
A translation eliminates \(b\) since \(I-M\) is invertible.
Diagonalize \(M\) with eigenvalues in a fixed order. Independent
scalings of its two eigenvectors reduce each coordinate of \(v\)
to zero or one. These affine conjugations are simultaneous similarities
of the homogeneous three-dimensional matrices. The common scalar
removed from the product is fixed by the letter counts.

There are at most four resulting similarity classes. The \(\binom84=70\)
linear arrangements have dihedral orbits of size at most sixteen.
Since \(70>4\cdot16\), two arrangements from distinct orbits give the
same class.
\end{proof}

Consequently \(m\) rows distinguish at most \(2^{m-1}-1\) letters
for every individual system with at least two letters. With four rows
there are only seven nontrivial cuts. The proof also gives an obstruction
for any fixed dimension with distinct expanding diagonal moduli in
the affine part. Each additional eigendirection doubles the upper
bound on the number of classes for a pair of dependent columns.

\section{A slow letter and eight integer generators}\label{application}

\subsection*{Decoding with a slow letter}
Assign the bit strings \(000,\ldots,111\) in increasing order to the
eight letters of Theorem~\ref{eight}. Use one row entirely off,
three rows reading the bits and one row entirely on. Let \(o\)
denote the first letter. The last row minus the first in \(G(u)\)
is \(1-Q(u)^{-1}\) by telescoping. For a nonempty word this determines
the scale left open in Lemma~\ref{readout}. We can therefore use the
three numbers
\[
 F_j(u)=\sum_{h=1}^L a_{j i_h}(1-q_{i_h})
                \prod_{b>h}q_{i_b},
\]
where \(j\) runs through the bit rows. These are \(-Q(u)G(u)_{j1}\).

Put \(\lambda=\sqrt{\e}\), \(s_0=\e^{-2}\) and
\(B=(1+s_0)s_0/(1-s_0)<0.179\).
The integer \(H=\log_\lambda|Q(u)|\) is the total weight.
All letters except \(o\) are marked by at least one bit and have
\(|q_i|\ge\e^2\). If a marked letter occurs, write \(u=o^r i v\)
with \(i\) the first such letter. Set \(E=q_i Q(v)\). Then
\begin{equation}\label{strip}
 F_j(u)=a_{ji}(q_i^{-1}-1)E+F_j(v),\qquad
 |F_j(v)|\le B|E|.
\end{equation}
Indeed, the consecutive products starting at marked letters decrease
in modulus by at least a factor \(\e^2\) each time, and
\(|q_i^{-1}-1|\le1+s_0\) at any such letter.

If every \(F_j\) vanishes, only \(o^H\) is possible. Otherwise let
\(M=\max_j|F_j|\). The bits of \(i\) are exactly the entries exceeding
\(M/3\) in modulus, since
\[
 3B<1-s_0-B,\qquad 1+s_0+B<3(1-s_0-B).
\]
In any active bit, \(|F_j|/|q_i^{-1}-1|\) estimates \(|E|\) with
relative error at most \(B/(1-s_0)<0.21\). The intervals
\([0.79\lambda^h,1.21\lambda^h]\) for integer \(h\) are disjoint.
Thus \(|E|=\lambda^h\) determines \(h\), giving \(r=H-h\) and
\(E=Q(u)q_o^{-r}\). Equation \eqref{strip} recovers \(F_j(v)\),
and \(Q(v)=E/q_i\). Iteration terminates since the weight decreases.
This and Proposition~\ref{fixedprop} prove Theorem~\ref{eight}.

\subsection*{Realization by a triangular connection}
We give an explicit source for the weights. For integers \(k\) let
\(\beta(k)\) count ordered factorizations \(|k|=ab\), \(a,b\ge2\),
and put \(\beta(0)=0\). Write \(c=(2\pi\ii)^{-1}\) and define
\[
 B_0(z)=\sum_{j\ge2}\beta(j)\frac{2z}{z^2-j^2},
 \qquad u_0(z)=\frac{\pi}{840}\cot\frac{\pi(z-1)}{840}.
\]
The series converges normally off the poles since
\(\sum_{j\ge2}\beta(j)j^{-2}=(\zeta(2)-1)^2\).
On \(\C\setminus\mathbb Z\) consider the equation
\begin{equation}\label{connection}
 \dd Y=c
 \begin{pmatrix}
 0&u_0(z)&0\\
 0&-B_0(z-1)&B_0(z)\\
 0&0&-B_0(z-1)-B_0(z+1)
 \end{pmatrix}Y\,\dd z .
\end{equation}
This uses the divisor kernel of \cite[Section~7]{H1}. For
\(n\in\{4,6,12,18,30,42,60,72\}\), both neighbors have weight zero
and neither \(n\) nor \(-n\) has residue class \(1\) modulo 840.
The residues at the two ends coincide with
\(N_n=c\beta(n)E_{23}\).

For precision we specify the identification between the two boundary
fibers. In the coordinate \(v=(z^2-n^2)/((n+1/10)^2-n^2)\) take
the normalized local solutions \(H_\pm(v)v^{N_n}\) with
\(H_\pm(0)=I\) near \(\pm n\). The holomorphic factors are upper
triangular and fix \(e_1\). In fact, substitution at degree \(j\ge1\)
requires inversion of \(jI-\operatorname{ad}N_n\), whose inverse is
a finite geometric series of norm \(O(1/j)\). For a regular part
\(\sum_{k\ge0}A_kv^k\) the resulting coefficient norms are bounded
by the coefficients of the scalar solution
\(y'=C\sum_{k\ge0}\|A_k\|v^k y,\ y(0)=1\), for a sufficiently large
\(C\). Both disks extend past \(|v|=1\) without meeting another pole.

Travel along the upper semicircle from \(n+1/10\) to \(-n-1/10\)
and return by the prescribed identification
\[
 H_+(1)\,\diag(1,1,-1)\,H_-(1)^{-1}.
\]
The middle factor takes \(N_n\) to \(-N_n\) by conjugation, so the
identification matches the boundary monodromies with reversed
orientation. This choice is extra data. The residue condition alone
allows other identifications. Use any fixed connecting paths from
a common base point and their inverses. For \(P\) use the positive
meridian at 4 based by such a path. Its local monodromy is \(I+E_{23}\),
whose upper triangular conjugates have the required \(p\ne0\).

The diagonal entries of \(H_\pm\) simply extend the scalar integrals
to the two centers, since the diagonal residues vanish there.
Write \(I_\pm=c\int_n^{-n}B_0(z\pm1)\,\dd z\) along an upper arc.
Each interior pole contributes half its residue weight to the real
part, by change of argument. Reflection and the oddness of \(B_0\)
give \(I_-=\overline{I_+}\). Hence
\[
 t_n=\exp(-I_-),\qquad
 \ell_n=-\exp(-I_--I_+),\qquad q_n=-\exp I_+ .
\]
In particular
\[
 \log|q_n|^2=2\Re I_+=\sum_{-n<k<n}\beta(k+1).
\]
The computation uses only finite divisor counts for the moduli.
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
\(n\)&4&6&12&18&30&42&60&72\\
\midrule
\(\beta(n)\)&1&2&4&4&6&6&10&10\\
\(2\Re I_+\)&1&4&20&42&98&164&274&356\\
\bottomrule
\end{tabular}
\end{center}
Thus \(|\ell_n|=|q_n|^{-2}\) and \(|t_n|=|q_n|^{-1}\).
The phases in the decoder are fixed by the integrals. No numerical
assumption about the other entries enters either bound.

\subsection*{Scope}
The row choices are nonadaptive. Independent similarity in each row
retains only the spectrum, since each nonempty product has three
distinct eigenvalues. For instance, \(iijj\) and \(ijij\) then agree
in every row. Inverses would also destroy uniqueness for unreduced
words. The results concern the ordering of a single word or a single
cycle. They do not reconstruct a branching graph.

\subsection*{Reproducibility}
Run \texttt{python3 -B verify.py} in \texttt{anc/} to reproduce the
opening ratios, the finite counts and the tests of the eight generators.
The file \texttt{replay.txt} records the outputs. The numerical tests
use stored transport data. The proofs establish the results for
arbitrary word lengths.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research on recovering cyclic words in the Complex Geometry of Integers program.

OpenAI's ChatGPT and Codex assisted with the mathematical development, including the projective readout, the counting argument for oriented cuts and the analysis of the eight generators. They also assisted with the literature review, proof checks, examples, verification software and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}